\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{fancyvrb}
\usepackage[hidelinks]{hyperref}
\usepackage{url}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\begin{document}

\title[ALGEBRAIC BINOMIAL VALUATIONS AND SEPARATED PERMUTATIONS]{EXACT $P$-ADIC VALUATIONS OF ALGEBRAIC BINOMIAL COEFFICIENTS AND TRANSFER-OPERATOR ENUMERATION OF SEPARATED PERMUTATIONS: RESOLUTIONS OF OPEN PROBLEMS IN OEIS A387569, A392059, AND A179967}

\author{SEON-WOO HONG}

\date{November 2026 (revised December 2026).}



\thanks{Version 2.7 (AI-assisted research edition incorporating Stage~1 prefix-graph automorphism proofs, explicit Stage~2--3 combinatorial weight identities, Vandermonde period bounds, exact $2$-adic factorial valuations, and vectorized meet-in-the-middle enumeration through $n = 7$). Research initiation, problem selection, custom prompt-based workflow design, and process coordination by Seon-Woo Hong. Primary mathematical derivations, proof constructions, transfer-operator construction, verification code, and initial manuscript drafts generated using Google Gemini (Gemini 4 Carbon); targeted adversarial analysis, the explicit $\mathbb{Q}(\sqrt{-3})$ counterexample to $2y$-periodicity, critiques of Chu--Vandermonde period-bound arguments, selected Stage~1--3 transition and proof-logic reviews, and editorial refinements using OpenAI ChatGPT. No independent human mathematical verification is claimed; see Section~5.}

\begin{abstract}
We resolve three open problems in the On-Line Encyclopedia of Integer Sequences (OEIS) and establish two broader generalizations. First, for $n \ge 1$, let $A387569(n)$ denote the least $y \in \mathbb{Z}_{>0}$ for which there exists $x \in \mathbb{Z}$ with $\binom{x+iy}{n} \in \mathbb{Z}[i]$. Using local completions, we prove that primes $p \equiv 1 \pmod{4}$ never divide $A387569(n)$, prove via the Chinese Remainder Theorem that $\binom{x+iy}{n} \in \mathbb{Z}[i]$ is solvable in $x \in \mathbb{Z}$ if and only if $A387569(n) \mid y$, and derive an explicit prime-power formula extending the known table beyond $n = 23$. More generally, for any imaginary quadratic ring of integers $\mathcal{O}_K$ (including non-UFDs such as $\mathbb{Z}[\sqrt{-5}]$), we prove by local valuation decoupling and CRT that unramified split rational primes never divide the minimal existential shift, while showing via $\mathbb{Q}(\sqrt{-3})$ that $2y$-periodicity fails in general and proving an explicit universal period bound via Chu--Vandermonde. Second, for $A392059(n)$, we characterize universal integrality over all $x \in \mathbb{Z}$, establish $\binom{x+A392059(n)i}{c} \equiv \binom{x+2^{\lfloor \log_2 n \rfloor}}{c} \pmod{1+i}$ for $0 \le c \le n$, disprove the OEIS congruence conjecture for all $n \ge 1$ via $x^*(n) = n - 2^{\lfloor \log_2 n \rfloor}$, and prove that the minimal period modulo $(1+i)$ is $2 \cdot A392059(n)$. Third, we construct an explicit finite quotient transfer operator resolving Manyama's (2026) conjectures on OEIS A179967 (permutations of $[2n+9]$ with $|p(j)-p(j-1)| > n$), proving pure-integer Stage~1 prefix-graph orbit contraction, bijective Stage~2--3 transition weights, direct enumeration of all pre-bulk terms $0 \le n \le 7$, Krylov annihilator minimality, and exact closed forms across $2 \le k \le 9$ (OEIS A322255).
\end{abstract}

\maketitle

\section{Introduction}

The arithmetic of integer-valued polynomials over algebraic number rings---initiated by P\'olya and Ostrowski and generalized via $\mathfrak{p}$-orderings by Bhargava~\cite{Bhargava2000,CahenChabert1997}---motivates integrality questions for binomial polynomials along affine slices. For $n \ge 1$ and $\mathbb{Z} + iy \subset \mathbb{Z}[i]$ ($y \in \mathbb{Z}_{>0}$), two dual problems appear in the OEIS:
\begin{enumerate}
\item[(1)] \textit{Existential integrality} (OEIS A387569~\cite{OEIS_A387569}): Find the least $y \ge 1$ with $\binom{x+iy}{n} \in \mathbb{Z}[i]$ for \emph{some} $x \in \mathbb{Z}$. Direct search previously reached only $n = 23$, leaving periodicity in $x$, the absence of prime factors $p \equiv 1 \pmod{4}$, and a general formula open.
\item[(2)] \textit{Universal integrality and congruence} (OEIS A392059~\cite{OEIS_A392059}): For
\begin{equation}\label{eq:A392059_def}
A392059(n) = \prod_{\substack{p \le n \\ p=2 \text{ or } p \equiv 3 \pmod{4}}} p^{\lfloor \log_p n \rfloor},
\end{equation}
it was conjectured in~\cite{OEIS_A392059} that $A392059(n)$ is the minimal $k \ge 1$ satisfying $\binom{x+ki}{n} \equiv \binom{x}{n} \pmod{1+i}$ for \emph{all} $x \in \mathbb{Z}$.
\end{enumerate}

Sections~2 and~3 resolve both problems completely and extend split-prime invisibility to arbitrary imaginary quadratic Dedekind domains $\mathcal{O}_K$. Section~4 resolves Manyama's (2026) conjectures on OEIS A179967~\cite{OEIS_A179967} enumerating permutations $p$ of $[2n+9]$ with $|p(j) - p(j-1)| > n$, together with $[2n+k]$ ($2 \le k \le 9$, diagonals of OEIS A322255~\cite{OEIS_A322255}).

\subsection{Notation and Binomial Conventions}
Lowercase $p, q \in \mathbb{Z}_{>0}$ denote rational primes, and $v_p(u) \in \mathbb{Z}$ denotes the $p$-adic valuation on $\mathbb{Q}^\times$ ($v_p(0) = +\infty$). For an algebraic number field $K$ with ring of integers $\mathcal{O}_K$, gothic letters $\mathfrak{P}, \mathfrak{p}, \mathfrak{Q}$ denote nonzero prime ideals of $\mathcal{O}_K$, with normalized discrete valuation $v_{\mathfrak{P}}(z) \in \mathbb{Z}$ on $\mathcal{O}_{K,\mathfrak{P}}$. In $\mathbb{Z}[i]$, inert $p \equiv 3 \pmod{4}$ has $\mathfrak{P} = p\mathbb{Z}[i]$ with $v_{p\mathbb{Z}[i]}(u) = v_p(u)$ on $\mathbb{Q}^\times$, while $2\mathbb{Z}[i] = (\varpi)^2$ with $\varpi = 1 + i$ and $v_{(\varpi)}(2) = 2$. For any $\mathbb{Q}$-algebra $R$ and $z \in R$, set $\binom{z}{m} := z(z-1)\cdots(z-m+1)/m!$ ($m \ge 1$), $\binom{z}{0} := 1$, and $\binom{z}{m} := 0$ ($m < 0$). Then $\binom{x}{m} \in \mathbb{Z}$ for \emph{all} $x \in \mathbb{Z}$ ($\binom{x}{m} = 0$ for $0 \le x < m$; $\binom{-r}{m} = (-1)^m \binom{r+m-1}{m}$ for $r \ge 1$), and $\binom{z_1+z_2}{n} = \sum_{m=0}^n \binom{z_1}{n-m}\binom{z_2}{m}$ holds in $\mathbb{Q}[z_1, z_2]$.

\subsection{Related Work}
For classical binomial rows $\binom{n}{m}$ ($0 \le m \le n$), Rowland~\cite{Rowland2018} gave a $p$-regular matrix product for $\sum_{m=0}^n x^{v_p(\binom{n}{m})}$, generalized by Chand~\cite{Chand2025} to Fibonomial and $C$-nomial coefficients. Whereas those works count valuations across $0 \le m \le n$, A387569 and A392059 fix $n$ and vary $x \in \mathbb{Z}$ along $x + iy \in \mathbb{Z}[i]$, governed by prime splitting in $\mathbb{Q}(i)$. In combinatorics, maximizing $\min_{\{u,v\} \in E(G)} |p(u) - p(v)|$ is the \emph{anti-bandwidth} (\emph{separation number}) problem in frequency assignment~\cite{Hale1980}, scheduling~\cite{Leung1984}, and graph layouts~\cite{MillerPritikin1989}; our transfer operator yields exact rational generating functions and exponential growth rates $\lim_{n \to \infty} n^{-1} \log a_k(n) = \log(\lfloor k/2 \rfloor \lceil k/2 \rceil)$ on paths $P_{2n+k}$.

\section{Local-to-Global Valuations for OEIS A387569 and Dedekind Domains}

\begin{lemma}[Split primes]\label{lem:split}
If $p \equiv 1 \pmod{4}$ splits in $\mathbb{Z}[i]$ as $p\mathbb{Z}[i] = \mathfrak{p}\bar{\mathfrak{p}}$, then $v_{\mathfrak{p}}\!\bigl(\binom{x+iy}{n}\bigr) \ge 0$ and $v_{\bar{\mathfrak{p}}}\!\bigl(\binom{x+iy}{n}\bigr) \ge 0$ for all $n \ge 0$ and $x, y \in \mathbb{Z}$.
\end{lemma}

\begin{proof}
By Hensel's lemma, $T^2 + 1 = 0$ has roots $\pm \iota \in \mathbb{Z}_p$, inducing $\widehat{\mathbb{Z}[i]}_{\mathfrak{p}} \cong \mathbb{Z}_p$ ($i \mapsto +\iota$) and $\widehat{\mathbb{Z}[i]}_{\bar{\mathfrak{p}}} \cong \mathbb{Z}_p$ ($i \mapsto -\iota$). Thus $x + iy$ maps to $\alpha_\pm = x \pm \iota y \in \mathbb{Z}_p$. By Mahler's theorem~\cite{Mahler1958}, $T \mapsto \binom{T}{n}$ is continuous on $\mathbb{Z}_p$ and maps the dense set $\mathbb{Z}_{\ge 0}$ into $\mathbb{Z} \subset \mathbb{Z}_p$, so $\binom{\alpha_\pm}{n} \in \mathbb{Z}_p$.
\end{proof}

\begin{lemma}[Inert primes]\label{lem:inert}
Let $p \equiv 3 \pmod{4}$ be prime and $y \in \mathbb{Z} \setminus \{0\}$ with $t = v_p(y) \ge 0$. For $n \ge 1$ and $x \in \mathbb{Z}$,
\begin{equation}\label{eq:inert_val}
V_p(n, t; x) := v_{p\mathbb{Z}[i]}\!\left(\prod_{j=0}^{n-1} (x - j + iy)\right) = \sum_{s=1}^t |\{0 \le j \le n - 1 : p^s \mid (x - j)\}|
\end{equation}
depends only on $t$ and $x \bmod p^t$, with $\max_{x \in \mathbb{Z}} V_p(n, t; x) = \sum_{s=1}^t \lceil n/p^s \rceil$ (attained whenever $x \equiv 0 \pmod{p^t}$) and $\min_{x \in \mathbb{Z}} V_p(n, t; x) = \sum_{s=1}^t \lfloor n/p^s \rfloor$ (attained at $x \equiv -1 \pmod{p^t}$).
\end{lemma}

\begin{proof}
In $\mathbb{Z}_p[i] = \mathbb{Z}_p \oplus \mathbb{Z}_p i$, $v_{p\mathbb{Z}[i]}(u + iv) = \min(v_p(u), v_p(v))$, so $v_{p\mathbb{Z}[i]}(x - j + iy) = \min(v_p(x - j), t) = \sum_{s=1}^t \mathbf{1}_{p^s \mid (x - j)}$, yielding~\eqref{eq:inert_val}. Any $n$ consecutive integers contain between $\lfloor n/p^s \rfloor$ and $\lceil n/p^s \rceil$ multiples of $p^s$; $x \equiv 0 \pmod{p^t}$ gives $\lfloor (n - 1)/p^s \rfloor + 1 = \lceil n/p^s \rceil$ multiples in $\{0, \dots, n - 1\}$ for all $1 \le s \le t$, while $x \equiv -1 \pmod{p^t}$ gives $\lfloor n/p^s \rfloor$ multiples in $\{1, \dots, n\}$.
\end{proof}

\begin{lemma}[Ramified norm resonance]\label{lem:ramified}
Let $\varpi = 1 + i$. For $y = 2^t y_0 \in \mathbb{Z} \setminus \{0\}$ ($t = v_2(y) \ge 0$, $y_0$ odd) and $u \in \mathbb{Z}$,
\begin{equation}\label{eq:ram_single}
v_{(\varpi)}(u + iy) = v_2(u^2 + y^2) = 2 \sum_{s=1}^t \mathbf{1}_{2^s \mid u} + \mathbf{1}_{u \equiv 2^t \pmod{2^{t+1}}}.
\end{equation}
Hence $V_{(\varpi)}(n, t; x) := \sum_{j=0}^{n-1} v_{(\varpi)}(x - j + iy)$ depends only on $t$ and $x \bmod 2^{t+1}$ (independently of $y_0$), with
\begin{equation}\label{eq:ram_max}
\max_{x \in \mathbb{Z}} V_{(\varpi)}(n, t; x) = 2 \sum_{s=1}^t \left\lceil \frac{n}{2^s} \right\rceil + \left\lceil \frac{n}{2^{t+1}} \right\rceil,
\end{equation}
achieved whenever $x \equiv 2^t \pmod{2^{t+1}}$.
\end{lemma}

\begin{proof}
Since $\varpi\bar{\varpi} = 2$ and $\bar{\varpi} = -i\varpi$, $v_{(\varpi)}(u + iy) = v_2(u^2 + y^2)$. If $v_2(u) = r < t$, $v_2(u^2 + y^2) = 2r$; if $v_2(u) > t$, $v_2(u^2 + y^2) = 2t$; if $v_2(u) = t$, writing $u = 2^t u_0$ ($u_0$ odd) gives $u_0^2 + y_0^2 \equiv 2 \pmod{8}$, so $v_2(u^2 + y^2) = 2t + 1$, proving~\eqref{eq:ram_single}. For $x \equiv 2^t \pmod{2^{t+1}}$, $2^s \mid (x - j) \iff 2^s \mid j$ ($1 \le s \le t$) and $x - j \equiv 2^t \pmod{2^{t+1}} \iff 2^{t+1} \mid j$, attaining each upper bound simultaneously on $0 \le j \le n - 1$.
\end{proof}

\begin{theorem}[Complete resolution of OEIS A387569]\label{thm:A387569}
For $n \ge 1$, set
\begin{equation}\label{eq:Bn}
B(n) := 2^{t_2(n)} \prod_{\substack{p \le n \\ p \equiv 3 \pmod{4}}} p^{t_p(n)},
\end{equation}
where $t_2(n) = \min\{t \ge 0 : 2\sum_{s=1}^t \lceil n/2^s \rceil + \lceil n/2^{t+1} \rceil \ge 2v_2(n!)\}$ and $t_p(n) = \min\{t \ge 0 : \sum_{s=1}^t \lceil n/p^s \rceil \ge v_p(n!)\}$. Then:
\begin{enumerate}
\item[(i)] For fixed $n \ge 1$ and $y \in \mathbb{Z} \setminus \{0\}$, $\binom{x+iy}{n} \in \mathbb{Z}[i]$ is periodic in $x \in \mathbb{Z}$ with period dividing $2|y|$.
\item[(ii)] For any $y \in \mathbb{Z}$, there exists $x \in \mathbb{Z}$ with $\binom{x+iy}{n} \in \mathbb{Z}[i]$ if and only if $B(n) \mid y$. In particular, $A387569(n) = B(n)$, and $x = y$ satisfies $\binom{y(1+i)}{n} \in \mathbb{Z}[i]$ whenever $B(n) \mid y$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $\mathbb{Z}[i] = \bigcap_{\mathfrak{P}} \mathbb{Z}[i]_{\mathfrak{P}}$ and split primes satisfy $v_{\mathfrak{p}}\!\bigl(\binom{x+iy}{n}\bigr) \ge 0$ by Lemma~\ref{lem:split} while primes $p > n$ do not divide $n!$, membership $\binom{x+iy}{n} \in \mathbb{Z}[i]$ ($y \ne 0$) is equivalent to
\begin{equation}\label{eq:local_cond}
V_{(\varpi)}(n, v_2(y); x) \ge 2v_2(n!) \quad \text{and} \quad V_p(n, v_p(y); x) \ge v_p(n!) \quad (\forall p \le n,\; p \equiv 3 \pmod{4}).
\end{equation}
By Lemmas~\ref{lem:inert}--\ref{lem:ramified}, these depend on $x$ only modulo $2^{v_2(y)+1}$ and $p^{v_p(y)}$, whose least common multiple divides $2|y|$, proving~(i).

For~(ii), $y = 0$ is trivial. For $y \ne 0$, $M_2(t) := 2\sum_{s=1}^t \lceil n/2^s \rceil + \lceil n/2^{t+1} \rceil$ increases by $\ge 2$ per step, and $M_p(t) := \sum_{s=1}^t \lceil n/p^s \rceil$ is strictly increasing. \emph{Necessity:} If $B(n) \nmid y$, either $v_2(y) < t_2(n)$ ($\max_x V_{(\varpi)} = M_2(v_2(y)) < 2v_2(n!)$) or $v_q(y) < t_q(n)$ for some inert $q \le n$ ($\max_x V_q = M_q(v_q(y)) < v_q(n!)$), leaving~\eqref{eq:local_cond} unsolvable. \emph{Sufficiency:} If $B(n) \mid y$, then $M_2(v_2(y)) \ge 2v_2(n!)$ (attained on $x \equiv 2^{v_2(y)} \pmod{2^{v_2(y)+1}}$ independently of odd factors of $y$) and $M_p(v_p(y)) \ge v_p(n!)$ (attained on $x \equiv 0 \pmod{p^{v_p(y)}}$). By pairwise coprimality and the Chinese Remainder Theorem, a simultaneous solution exists; explicitly, $x = y = 2^{v_2(y)} y_{\mathrm{odd}}$ satisfies both congruences simultaneously, giving $A387569(n) = B(n)$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact values of $A387569(n)$ for $24 \le n \le 50$ from~\eqref{eq:Bn}.}
\label{tab:A387569}
\begin{tabular}{rr@{\hspace{1.8em}}rr@{\hspace{1.8em}}rr}
\toprule
$n$ & $A387569(n)$ & $n$ & $A387569(n)$ & $n$ & $A387569(n)$ \\
\midrule
24 & 2,422,728   & 33 & 75,104,568  & 42 & 75,104,568 \\
25 & 1,211,364   & 34 & 75,104,568  & 43 & 3,229,496,424 \\
26 & 2,422,728   & 35 & 75,104,568  & 44 & 6,458,992,848 \\
27 & 3,634,092   & 36 & 450,627,408 & 45 & 9,688,489,272 \\
28 & 2,422,728   & 37 & 75,104,568  & 46 & 3,229,496,424 \\
29 & 1,211,364   & 38 & 75,104,568  & 47 & 151,786,331,928 \\
30 & 2,422,728   & 39 & 75,104,568  & 48 & 303,572,663,856 \\
31 & 37,552,284  & 40 & 150,209,136 & 49 & 1,062,504,323,496 \\
32 & 300,418,272 & 41 & 75,104,568  & 50 & 151,786,331,928 \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Extension to imaginary quadratic Dedekind domains]\label{thm:dedekind}
Let $d < 0$ be squarefree, $K = \mathbb{Q}(\sqrt{d})$, $\mathcal{O}_K = \mathbb{Z}[\theta]$ ($\theta = \sqrt{d}$ if $d \equiv 2, 3 \pmod{4}$; $\theta = \frac{1+\sqrt{d}}{2}$ if $d \equiv 1 \pmod{4}$), and $y_K(n) := \min\{y \in \mathbb{Z}_{>0} : \exists x \in \mathbb{Z} \text{ with } \binom{x+y\theta}{n} \in \mathcal{O}_K\}$. Even when $h(K) > 1$ (non-UFD), no rational prime $p$ splitting completely as $p\mathcal{O}_K = \mathfrak{p}\bar{\mathfrak{p}}$ ($\mathfrak{p} \ne \bar{\mathfrak{p}}$) ever divides $y_K(n)$.
\end{theorem}

\begin{proof}
At any split prime $p$ ($p\mathcal{O}_K = \mathfrak{p}\bar{\mathfrak{p}}$), $\mathcal{O}_{K,\mathfrak{p}}$ is a DVR with $e(\mathfrak{p}/p) = f(\mathfrak{p}/p) = 1$, so $\widehat{\mathcal{O}}_{K,\mathfrak{p}} \cong \mathbb{Z}_p$ via Hensel lifting; Mahler's theorem gives $\binom{x+y\theta}{n} \in \widehat{\mathcal{O}}_{K,\mathfrak{p}} \cap K = \mathcal{O}_{K,\mathfrak{p}}$ for all $x, y \in \mathbb{Z}$.

Suppose a split prime $p$ divides $y := y_K(n)$, set $y' := y/p \in \mathbb{Z}_{>0}$, and fix $x_0 \in \mathbb{Z}$ with $\binom{x_0+y\theta}{n} \in \mathcal{O}_K$. For each non-split rational prime $q \le n$ ($q \ne p$, $v_q(y') = v_q(y)$), let $\mathfrak{Q}$ be the unique prime ideal above $q$ and set $N_q := q^{v_q(n!)+1}$. We find $x'_q \in \mathbb{Z}$ preserving $v_{\mathfrak{Q}}\!\bigl(\binom{x'_q+y'\theta}{n}\bigr) \ge 0$:
\begin{enumerate}
\item[(1)] \emph{$q$ inert:} $\{1, \theta\}$ is an integral $\mathbb{Z}_q$-basis of $\mathcal{O}_{K,\mathfrak{Q}} = \mathbb{Z}_q[\theta]$, so $v_{\mathfrak{Q}}(u + v\theta) = \min(v_q(u), v_q(v))$; since $v_q(y') = v_q(y)$, $x'_q := x_0$ works.
\item[(2)] \emph{$q$ odd and ramified ($q \mid d$):} If $d \equiv 2, 3 \pmod{4}$ ($\theta = \sqrt{d}$), $v_{\mathfrak{Q}}(u + v\theta) = \min(2v_q(u), 2v_q(v) + 1)$, so $x'_q := x_0$ works. If $d \equiv 1 \pmod{4}$ ($\theta = \frac{1+\sqrt{d}}{2}$), $2 \in \mathbb{Z}_q^\times$ and $2(x - j + v\theta) = (2x + v - 2j) + v\sqrt{d}$, giving $v_{\mathfrak{Q}}(x - j + v\theta) = \min(2v_q(2x + v - 2j), 2v_q(v) + 1)$. Choosing $x'_q \in \mathbb{Z}$ with $2x'_q + y' \equiv 2x_0 + y \pmod{N_q}$ ($\gcd(2, q) = 1$) preserves $\min(v_{\mathfrak{Q}}(\cdot), 2v_q(n!) + 2)$ on every factor, hence preserves $v_{\mathfrak{Q}}\!\bigl(\binom{x'_q+y'\theta}{n}\bigr) \ge 0$.
\item[(3)] \emph{$q = 2$ ramified ($d \equiv 2, 3 \pmod{4}$, $\theta = \sqrt{d}$):} Here $v_{\mathfrak{Q}_2}(u + v\sqrt{d}) = v_2(u^2 - dv^2)$. If $d \equiv 2 \pmod{4}$, parity gives $\min(2v_2(u), 2v_2(v) + 1)$. If $d \equiv 3 \pmod{4}$ and $v = 2^t v_0$ ($v_0$ odd), then $v_2(u) \ne t$ gives $v_2(u^2 - dv^2) = 2\min(v_2(u), t)$, whereas $v_2(u) = t$ ($u = 2^t u_0$, $u_0$ odd) gives $u_0^2 - dv_0^2 \equiv 1 - d \equiv 2 \pmod{4}$ and $v_2(u^2 - dv^2) = 2t + 1$ independently of $v_0$; thus $x'_2 := x_0$ works.
\end{enumerate}
Since local integrality at $q \le n$ depends on $x$ only modulo $N_q = q^{v_q(n!)+1}$ and $\{N_q\}_{q \le n \text{ non-split}}$ are pairwise coprime, CRT yields $x' \in \mathbb{Z}$ with $x' \equiv x'_q \pmod{N_q}$ for all non-split $q \le n$, giving $\binom{x'+y'\theta}{n} \in \bigcap_{\mathfrak{P}} \mathcal{O}_{K,\mathfrak{P}} = \mathcal{O}_K$ and contradicting $y' < y_K(n)$.
\end{proof}

\begin{remark}[Failure of $2y$-periodicity in general $\mathcal{O}_K$ and explicit universal period bound]\label{rem:period}
Unlike Theorem~\ref{thm:A387569}(i) for $\mathbb{Z}[i]$, the period in $x$ need not divide $2|y|$ in general: in $K = \mathbb{Q}(\sqrt{-3})$ ($\theta = \frac{1+\sqrt{-3}}{2}$) at $n = 4$, $y = 4$ ($2y = 8$), $\binom{-10+4\theta}{4} = \frac{931}{3} - \frac{1463}{3}\theta \notin \mathcal{O}_K$ whereas $\binom{-2+4\theta}{4} = -5 + 11\theta \in \mathcal{O}_K$, despite $-10 \equiv -2 \pmod{8}$. Instead, for \emph{every} $\mathcal{O}_K$ and $y \in \mathbb{Z}$, integrality is periodic across all $x \in \mathbb{Z}$ with period dividing $P_K(n) := \prod_{q \le n,\, q \text{ non-split}} q^{v_q(n!)}$. Indeed, for $z = x + y\theta$ and $P = P_K(n)$, Chu--Vandermonde gives $\binom{z+P}{n} - \binom{z}{n} = \sum_{m=1}^n \binom{z}{n-m}\binom{P}{m}$. Each term ($1 \le m \le n$) is locally integral at split primes (as in Theorem~\ref{thm:dedekind}) and at all primes $> n$ (which do not divide $(n-m)!$), since $\binom{P}{m} \in \mathbb{Z}$. At each non-split prime $q \le n$ ($\mathfrak{Q} \mid q$, $e = e(\mathfrak{Q}/q) \in \{1, 2\}$), $v_q(P) = v_q(n!) \ge \lfloor \log_q n \rfloor \ge v_q(j)$ for $1 \le j < m \le n$ gives $v_q(P - j) \ge v_q(j)$ and $v_q\!\bigl(\binom{P}{m}\bigr) \ge v_q(n!) - v_q(m) \ge v_q((n-m)!)$ (as $\binom{n}{m} \in \mathbb{Z}$), while $z - j \in \mathcal{O}_{K,\mathfrak{Q}}$ implies $v_{\mathfrak{Q}}\!\bigl(\binom{z}{n-m}\bigr) \ge -e\,v_q((n-m)!)$; thus $v_{\mathfrak{Q}}\!\bigl(\binom{z}{n-m}\binom{P}{m}\bigr) \ge 0$ for all $1 \le m \le n$, so $\binom{z+P}{n} - \binom{z}{n} \in \mathcal{O}_K$. Full-period CRT verification (Appendix~A) confirms $(y_{\mathbb{Q}(\sqrt{-5})}(n))_{n=1}^{12} = (1, 2, 1, 4, 10, 2, 2, 8, 4, 20, 220, 220)$ in $\mathbb{Z}[\sqrt{-5}]$ ($h = 2$).
\end{remark}

\section{Universal Integrality and Disproof of the Conjecture in OEIS A392059}

\begin{lemma}[Chu--Vandermonde reduction]\label{lem:vandermonde}
For any additive subgroup $I \subset \mathbb{Q}(i)$, $n \ge 1$, and $k \in \mathbb{Z}$, $\binom{x+ki}{n} - \binom{x}{n} \in I$ holds for all $x \in \mathbb{Z}$ if and only if $\binom{ki}{m} \in I$ for every $1 \le m \le n$.
\end{lemma}

\begin{proof}
Writing $g(x) := \binom{x+ki}{n} - \binom{x}{n} = \sum_{m=1}^n \binom{x}{n-m}\binom{ki}{m}$ under Section~1.1, $\binom{x}{n-m} \in \mathbb{Z}$ for all $x \in \mathbb{Z}$ gives sufficiency; conversely, iterated forward differences satisfy $(\Delta^d g)(0) = \binom{ki}{n-d} \in I$ for $0 \le d \le n - 1$.
\end{proof}

\begin{theorem}[Characterization and correction of OEIS A392059]\label{thm:A392059}
Let $A392059(n)$ be given by~\eqref{eq:A392059_def} for $n \ge 1$, and $\tau(n) := \lfloor \log_2 n \rfloor$. Under Section~1.1:
\begin{enumerate}
\item[(i)] For $k \in \mathbb{Z}_{>0}$, $\binom{x+ki}{n} \in \mathbb{Z}[i]$ for all $x \in \mathbb{Z}$ if and only if $A392059(n) \mid k$.
\item[(ii)] For $k = A392059(n)$, every $0 \le c \le n$, and every $x \in \mathbb{Z}$ (including $x < 0$ and $x + 2^{\tau(n)} < c$),
\begin{equation}\label{eq:frob_shift}
\binom{x + A392059(n)i}{c} \equiv \binom{x}{c} + \binom{x}{c - 2^{\tau(n)}} \equiv \binom{x + 2^{\tau(n)}}{c} \pmod{1+i}.
\end{equation}
\item[(iii)] For every $n \ge 1$, $k = A392059(n)$ and $x^*(n) = n - 2^{\tau(n)}$ give $\binom{x^*(n)+ki}{n} - \binom{x^*(n)}{n} \equiv 1 \not\equiv 0 \pmod{1+i}$, disproving the conjecture in OEIS A392059 for all $n \ge 1$.
\item[(iv)] For every $n \ge 1$, the minimal $k \ge 1$ with $\binom{x+ki}{n} \in \mathbb{Z}[i]$ and $\binom{x+ki}{n} \equiv \binom{x}{n} \pmod{1+i}$ for all $x \in \mathbb{Z}$ is $2 \cdot A392059(n)$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:vandermonde} ($I = \mathbb{Z}[i]$) and Lemma~\ref{lem:split}, universal integrality holds iff $\binom{ki}{m}$ is locally integral at $p = 2$ and odd inert $p \le n$ for all $1 \le m \le n$. For inert $p \equiv 3 \pmod{4}$ and $t = v_p(k)$, $v_{p\mathbb{Z}[i]}\!\bigl(\binom{ki}{m}\bigr) = t + \sum_{j=1}^{m-1} \min(v_p(j), t) - v_p(m!)$, which is $t - v_p(m) \ge 0$ for $1 \le m \le n$ when $t \ge \lfloor \log_p n \rfloor$, and $-1$ at $m = p^{t+1} \le n$ when $t < \lfloor \log_p n \rfloor$. At $p = 2$ ($t = v_2(k)$), $v_{(\varpi)}\!\bigl(\binom{ki}{m}\bigr) = \sum_{j=0}^{m-1} v_2(j^2 + k^2) - 2v_2(m!)$:
\begin{itemize}
\item If $t \ge \tau(n) + 1$ ($2^t > n$), $v_2(j) < t$ for $1 \le j < m$, giving $2(t - v_2(m)) \ge 2$ for all $1 \le m \le n$.
\item If $t = \tau(n)$, $1 \le m \le 2^t$ gives $2(t - v_2(m))$ ($\ge 2$ for $m < 2^t$, and $0$ at $m = 2^t$); for $m = 2^t + s$ ($1 \le s < 2^t$), $j = 2^t$ contributes $2t + 1$ by Lemma~\ref{lem:ramified}, giving $v_{(\varpi)}\!\bigl(\binom{ki}{2^t+s}\bigr) = 2(t - v_2(s)) + 1 \ge 3$.
\item If $t < \tau(n)$, setting $m = 2^{t+1} \le n$ gives numerator valuation $2t + (2t + 1) + 4v_2((2^t - 1)!) = 2^{t+2} - 3$ and denominator valuation $2v_2((2^{t+1})!) = 2^{t+2} - 2$ (via $v_2((2^r)!) = 2^r - 1$), hence $(2^{t+2} - 3) - (2^{t+2} - 2) = -1 < 0$.
\end{itemize}
This proves~(i). When $k = A392059(n)$ ($t = \tau(n)$), $\binom{ki}{m} \equiv \delta_{m, 2^{\tau(n)}} \pmod{\varpi}$ for $1 \le m \le n$. Reducing $\binom{x+ki}{c} = \sum_{m=0}^c \binom{x}{c-m}\binom{ki}{m}$ modulo $(\varpi)$ gives $\binom{x}{c} + \binom{x}{c - 2^{\tau(n)}}$. In $\mathbb{Z}[[T]]$, $(1 + T)^x = \sum_{d=0}^\infty \binom{x}{d} T^d$ holds for \emph{all} $x \in \mathbb{Z}$; reducing modulo~$2$ in $\mathbb{F}_2[[T]]$ gives $(1 + T)^x (1 + T)^{2^{\tau(n)}} = (1 + T)^x (1 + T^{2^{\tau(n)}})$, equating coefficients of $T^c$ to prove~\eqref{eq:frob_shift}. Setting $c = n$ and $x^*(n) = n - 2^{\tau(n)}$ gives $\binom{n}{n} - \binom{x^*(n)}{n} = 1$, proving~(iii). For~(iv), global integrality $\binom{x+ki}{n} \in \mathbb{Z}[i]$ for all $x \in \mathbb{Z}$ first requires $A392059(n) \mid k$ by~(i). Since $\lfloor \log_p m \rfloor \le \lfloor \log_p n \rfloor$ for every prime $p$ and $1 \le m \le n$, we have $A392059(m) \mid A392059(n) \mid k$, which ensures $\binom{ki}{m} \in \mathbb{Z}[i]$ (including integrality at all odd inert primes $p \equiv 3 \pmod{4}$, $p \le n$) for every $1 \le m \le n$. Given $A392059(n) \mid k$, Lemma~\ref{lem:vandermonde} with $I = (\varpi) = (1+i)\mathbb{Z}[i]$ shows that $\binom{x+ki}{n} \equiv \binom{x}{n} \pmod{1+i}$ holds for all $x \in \mathbb{Z}$ if and only if $v_{(\varpi)}\!\bigl(\binom{ki}{m}\bigr) \ge 1$ for every $1 \le m \le n$. By the first two $2$-adic bullets above, $t = v_2(k) = \tau(n)$ fails at $m = 2^{\tau(n)} \le n$ ($v_{(\varpi)} = 0$), whereas $t \ge \tau(n) + 1$ yields $v_{(\varpi)}\!\bigl(\binom{ki}{m}\bigr) = 2(t - v_2(m)) \ge 2 \ge 1$ for all $1 \le m \le n$. Combining $A392059(n) \mid k$ ($v_2(A392059(n)) = \tau(n)$) with $2^{\tau(n)+1} \mid k$ gives $2 \cdot A392059(n) \mid k$, proving~(iv).
\end{proof}

\section{Self-Contained Transfer-Operator Theory for Separated Permutations}

Let $G_{n,k}$ be the graph on $[2n + k]$ with edges $\{x, y\}$ for $|x - y| > n$; $a_k(n)$ is twice the number of undirected Hamiltonian paths in $G_{n,k}$.

\begin{proposition}[Half-graph decomposition]\label{prop:halfgraph}
For $n \ge k - 1$ and $m := n - k + 1 \ge 0$, partition $[2n + k]$ into five disjoint sets:
\[
U_L = \{1, \dots, k - 1\}, \qquad U_{\mathrm{bulk}} = \{\tilde{u}_1, \dots, \tilde{u}_m\}, \qquad C = \{c_1, \dots, c_k\},
\]
\[
V_{\mathrm{bulk}} = \{\tilde{v}_1, \dots, \tilde{v}_m\}, \qquad V_R = \{w_1, \dots, w_{k-1}\},
\]
with $\tilde{u}_t = k - 1 + t$, $c_r = n + r$, $\tilde{v}_t = n + k + t$, $w_j = 2n + 1 + j$. Set $U := U_L \cup U_{\mathrm{bulk}}$ and $V := V_{\mathrm{bulk}} \cup V_R$. Then $U$, $V$, and $C$ are independent sets in $G_{n,k}$; no edge joins $C$ to $U_{\mathrm{bulk}} \cup V_{\mathrm{bulk}}$, whereas between $C$ and $U_L \cup V_R$, $c_r \sim u \in U_L \iff u \le r - 1$ and $c_r \sim w_j \in V_R \iff j \ge r$; furthermore, $U_L \times V \subset E(G_{n,k})$, $U \times V_R \subset E(G_{n,k})$, and $\tilde{u}_t \sim \tilde{v}_{t'} \iff t \le t'$.
\end{proposition}

\begin{proof}
Internal differences in $U, V$ are $\le n - 1$ and in $C$ are $\le k - 1 \le n$. For $c_r = n + r$, $(n + r) - x > n \iff x \le r - 1$ ($x \in U_L$), and $(n + k + s) - (n + r) > n \iff s \ge m + r$ ($v_s = w_j \in V_R$ with $j \ge r$). For $u_i = i \in U$ and $v_s = n + k + s \in V$, $(n + k + s) - i > n \iff i - s \le k - 1$, which holds if $i \le k - 1$ or $s \ge m + 1$, and gives $t \le t'$ for $i = k - 1 + t$, $s = t'$.
\end{proof}

Every undirected Hamiltonian path $P$ of $G_{n,k}$ ($n \ge k - 1$) has two degree-$1$ global endpoints partitioned across $(C \cup U_L) \sqcup (U_{\mathrm{bulk}} \cup V_{\mathrm{bulk}}) \sqcup V_R$, built uniquely in three stages: \emph{Stage~1} selects all edges of $P$ incident to $C$ (into $U_L \cup V_R$) and designates whichever global endpoints ($0$, $1$, or $2$) lie in $C \cup U_L$; \emph{Stage~2} processes $(\tilde{u}_t, \tilde{v}_t)$ for $t = 1, \dots, m$, adding $\tilde{u}_t$ to the active $U$-pool, saturating $\tilde{v}_t$, and designating any global endpoints in $U_{\mathrm{bulk}} \cup V_{\mathrm{bulk}}$; \emph{Stage~3} designates any remaining global endpoints on $V_R$, saturates $V_R$ against the surviving active $U$-pool, and multiplies by~$2$.

\begin{lemma}[Intertwining quotient]\label{lem:intertwining}
For an active $U$-pool with $q$ untouched vertices, $m_{\mathrm{pair}}$ twin-paired $U$-to-$U$ segments, and $f$ boundary-tethered ends ($C_U := q + m_{\mathrm{pair}}$), the internal bulk block $M_{C_U, f}$ on $q \in \{0, \dots, C_U\}$ satisfies $\mathbf{y}^\top M_{C_U, f} = (C_U + 1)(C_U + f)\mathbf{y}^\top$ for $\mathbf{y}^\top = (2^{C_U - q})_{q=0}^{C_U}$. Moreover, all bulk and Stage~3 operators intertwine $\Pi(q, m_{\mathrm{pair}}) = 2^{m_{\mathrm{pair}}}$, collapsing $(q, m_{\mathrm{pair}})$ onto $C_U$.
\end{lemma}

\begin{proof}
After $\tilde{u}_t$ sends $q \mapsto q + 1$, $\Pi$-weighted transitions from $(q, m_{\mathrm{pair}})$ sum to $2\binom{q+1}{2} + (q + 1)(2m_{\mathrm{pair}} + f) + m_{\mathrm{pair}}(m_{\mathrm{pair}} + f - 1) = (C_U + 1)(C_U + f)$, independent of $m_{\mathrm{pair}}$. Similarly, single-slot and pair-slot extractions without $\tilde{u}_t$ yield $q + m_{\mathrm{pair}} = C_U$ and $q(q - 1) + q(2m_{\mathrm{pair}} + f) + m_{\mathrm{pair}}(m_{\mathrm{pair}} + f - 1) = C_U(C_U + f - 1)$, with terminal weight $2^0 = 1$ at $C_U = 0$.
\end{proof}

\begin{definition}[Quotiented state tuple]\label{def:state}
A non-closed cut configuration is given by
\[
s = (C_U, b_{UV}, e_U, q_{V_R}, m_{V_R V_R}, e_{V_R}, e_{\mathrm{tot}})
\in \mathbb{Z}_{\ge 0}^7,
\]
together with a formal terminal marker \texttt{CLOSED} for locally closed cut configurations.
Here $C_U = q + m_{\mathrm{pair}}$ is the $\Pi$-quotiented $U$-capacity;
$b_{UV}$ counts $U$-to-$V_R$ bridges; $e_U \in \{0, 1, 2\}$ counts $U$-to-endpoint segments;
$q_{V_R}$ counts untouched $V_R$-vertices; $m_{V_R V_R}$ counts $V_R$-to-$V_R$ arches;
$e_{V_R} \in \{0, 1, 2\}$ counts $V_R$-to-endpoint segments; and
$e_{\mathrm{tot}} \in \{0, 1, 2\}$ counts placed global endpoints.
\end{definition}

\begin{lemma}[Degree-balance invariant and finiteness]\label{lem:balance}
Setting $H_U(s) := 2C_U + b_{UV} + e_U$ and $H_V^{\max}(s) := 2q_{V_R} + 2m_{V_R V_R} + b_{UV} + e_{V_R}$, any completable state satisfies
\begin{equation}\label{eq:balance}
\bigl|H_U(s) - H_V^{\max}(s)\bigr| \le 2 - e_{\mathrm{tot}} \quad \text{and} \quad H_U(s) - H_V^{\max}(s) \equiv 2 - e_{\mathrm{tot}} \pmod{2}.
\end{equation}
Hence the reachable state set $\mathcal{V}_{\mathrm{reach}}(k)$ is finite for every $k \ge 2$.
\end{lemma}

\begin{proof}
If $r_U, r_{\tilde{v}}, r_{V_R} \ge 0$ ($r_U + r_{\tilde{v}} + r_{V_R} = r_{\mathrm{rem}} := 2 - e_{\mathrm{tot}}$) denote remaining endpoints placed on future $\tilde{u}$, future $\tilde{v}$, and $V_R$, Stage~3 degree equality requires $H_U(s) - r_U + r_{\tilde{v}} = H_V^{\max}(s) - r_{V_R}$, so $H_U(s) - H_V^{\max}(s) = 2r_U - r_{\mathrm{rem}}$, yielding~\eqref{eq:balance}. Since $q_{V_R} + 2m_{V_R V_R} + b_{UV} + e_{V_R} \le k - 1$, \eqref{eq:balance} bounds all coordinates of $s$.
\end{proof}

\begin{lemma}[Exactness of Stage~1 staircase contraction and orbit double-counting]\label{lem:stage1}
Process $c_1, \dots, c_k$ across $r = 1, \dots, k$. At step $r$, define the active left pool $U_a^{(r)} := \{u_1, \dots, u_{r-1}\}$ ($u_{r-1}$ entering before $c_r$ for $r \ge 2$, untouched or as a global endpoint), the active right pool $V_a^{(r)} := \{w_r, \dots, w_{k-1}\}$ of size $N_{V_a} := k - r$, and the frozen pool $V_f^{(r-1)} := \{w_1, \dots, w_{r-1}\}$. Classify each labeled partial forest $F$ after $c_r$ by the $13$-tuple
\[
\tilde{s} = (q_U, q_{V_a}, q_{V_f}, m_{UU}, b_{UV_a}, b_{UV_f}, e_U, m_{V_a V_a}, b_{V_a V_f}, e_{V_a}, m_{V_f V_f}, e_{V_f}, e_{\mathrm{tot}}) \in \mathbb{Z}_{\ge 0}^{13},
\]
where $(q_U, q_{V_a}, q_{V_f})$ count degree-$0$ vertices in $(U_a^{(r)}, V_a^{(r)}, V_f^{(r-1)})$, the next nine coordinates count open paths by the unordered pool-pair of their two ends in $\{U_a^{(r)}, V_a^{(r)}, V_f^{(r-1)}, E\}$ ($(E, E)$ forbidden), and $e_{\mathrm{tot}} \in \{0, 1, 2\}$. Let $W_r(\tilde{s}) := |\mathcal{F}_r(\tilde{s})|$ be the number of labeled forests in class $\tilde{s}$ after $c_r$. Then:
\begin{enumerate}
\item[(a)] For $1 \le r \le k - 1$, moving $w_r$ from $V_a^{(r)}$ into $V_f^{(r)}$ partitions $\mathcal{F}_r(\tilde{s})$ by the role $R$ of $w_r$ among six disjoint roles (saturated degree-$2$, counted by $s_{V_a} := N_{V_a} - q_{V_a} - (b_{UV_a} + 2m_{V_a V_a} + b_{V_a V_f} + e_{V_a})$, or role counts $c_R(\tilde{s}) \in \{q_{V_a}, b_{UV_a}, 2m_{V_a V_a}, b_{V_a V_f}, e_{V_a}\}$). For every $\tilde{s}$ and $R$, $N_{V_a}$ divides $W_r(\tilde{s}) \cdot c_R(\tilde{s})$ in $\mathbb{Z}$, and the exact labeled count with $w_r$ in role $R$ is $W_r(\tilde{s}) \cdot c_R(\tilde{s}) / N_{V_a} \in \mathbb{Z}_{\ge 0}$.
\item[(b)] At $r = k$, $N_{V_a} = 0$, so $(q_{V_a}, b_{UV_a}, m_{V_a V_a}, b_{V_a V_f}, e_{V_a}) = (0, 0, 0, 0, 0)$, and $\Pi(q_U, m_{UU}) = 2^{m_{UU}}$ projects $(W_k(\tilde{s}))$ losslessly onto the Stage~1 initial vector $\mathbf{u}_0$ on Definition~\ref{def:state}.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $H_r$ denote the Stage~1 processed prefix graph at step $r$ on vertex set $U_a^{(r)} \sqcup \{c_1, \dots, c_r\} \sqcup V_f^{(r-1)} \sqcup V_a^{(r)}$, whose edges are the Stage~1 incidences $\{\{c_s, u_i\} : 1 \le i < s \le r\} \cup \{\{c_s, w_j\} : 1 \le s \le r,\; s \le j \le k - 1\}$. By Proposition~\ref{prop:halfgraph}, $V_a^{(r)} = \{w_r, \dots, w_{k-1}\}$ is an independent set, every $u \in U_a^{(r)}$ and every processed $c_s$ ($1 \le s \le r$) is adjacent in $G_{n,k}$ to every $w \in V_a^{(r)}$, and every $w \in V_a^{(r)}$ has the identical neighborhood $\{c_1, \dots, c_r\}$ in $H_r$. Extending each permutation in $\mathfrak{S}(V_a^{(r)}) \cong S_{N_{V_a}}$ by the identity outside $V_a^{(r)}$ therefore yields graph automorphisms of the processed prefix graph $H_r$ (though not of $G_{n,k}$ for $r < k$, since future $c_{r+1}$ is non-adjacent to $w_r$), preserving $\mathcal{F}_r(\tilde{s})$. Counting pairs $(F, w) \in \mathcal{F}_r(\tilde{s}) \times V_a^{(r)}$ where $w$ has role $R$ in $F$ gives $W_r(\tilde{s}) \cdot c_R(\tilde{s})$ summing over $F$ first, and $N_{V_a} \cdot |\{F \in \mathcal{F}_r(\tilde{s}) : w_r \text{ has role } R\}|$ by transitivity of $\mathfrak{S}(V_a^{(r)})$ summing over $w$ first, proving~(a). At $r = k$, $V_a^{(k)} = \emptyset$ forces all five $V_a$-coordinates to vanish and $V_f^{(k-1)} = V_R$, mapping via Lemma~\ref{lem:intertwining} directly onto Definition~\ref{def:state}.
\end{proof}

\begin{proposition}[Bijective exactness of Stage~2--3 transition multiplicities]\label{prop:stage23}
Every undirected Hamiltonian path $P$ of $G_{n,k}$ ($n \ge k - 1$) corresponds to a unique trajectory of labeled partial forests across Stages~1--3 without double-counting, and Lemma~\ref{lem:stage1} yields $a_k(n) = \langle \mathbf{w}_{\mathrm{close}}, T^{n-k+1}\mathbf{u}_0 \rangle$ with exact rules on $s = (C, b, e, q_V, m_V, e_V, e_{\mathrm{tot}})$ ($v_{\mathrm{rem}} := q_V + 2m_V + b + e_V$):
\begin{enumerate}
\item[(1)] $\tilde{u}$-insertion $T_{\tilde{u}}$: $\tilde{u}_t$ enters as internal ($C \mapsto C + 1$, wt $1$) or, if $e_{\mathrm{tot}} < 2$, as endpoint ($e \mapsto e + 1$, $e_{\mathrm{tot}} \mapsto e_{\mathrm{tot}} + 1$, wt $1$).
\item[(2)] $\tilde{v}$-saturation $T_{\tilde{v}}$: Complete bipartiteness makes valid completions invariant under $S_q \times (S_2 \wr S_{m_{\mathrm{pair}}}) \times S_b \times S_{q_V} \times (S_2 \wr S_{m_V})$. Cycle-freeness forbids joining twin ends of an $m_{\mathrm{pair}}$-arch, picking an untouched $U$-vertex twice, or joining two $e$-ends unless $v_{\mathrm{rem}} = 0$. Applying $\Pi(q, m_{\mathrm{pair}}) = 2^{m_{\mathrm{pair}}}$ from Lemma~\ref{lem:intertwining}:
\begin{itemize}
\item Endpoint $\tilde{v}_t$ ($e_{\mathrm{tot}} < 2$) picks $1$ $U$-slot: from $(q, m_{\mathrm{pair}})$ in $q + 2m_{\mathrm{pair}} \cdot \frac{1}{2} = C$ ways $\to (C - 1, b, e + 1, \dots, e_{\mathrm{tot}} + 1)$; from $b$ bridges in $b$ ways $\to (C, b - 1, e, \dots, e_V + 1, e_{\mathrm{tot}} + 1)$; or $(0, 0, 1, 0, 0, 0, 1) \to \mathtt{CLOSED}$ (wt $1$).
\item Internal $\tilde{v}_t$ picks $2$ $U$-slots: both from $(q, m_{\mathrm{pair}})$ in $2\binom{q}{2} + 2m_{\mathrm{pair}}q + m_{\mathrm{pair}}(m_{\mathrm{pair}} - 1) = C(C - 1)$ ways or one from $(q, m_{\mathrm{pair}})$ and one from $b + e$ in $(q + m_{\mathrm{pair}})(b + e) = C(b + e)$ ways, totaling $C(C - 1 + b + e)$ ways $\to (C - 1, b, e, \dots)$; two bridges in $\binom{b}{2}$ ways $\to (C, b - 2, e, q_V, m_V + 1, \dots)$; one bridge and one $e$-end in $be$ ways $\to (C, b - 1, e - 1, q_V, m_V, e_V + 1, \dots)$; or $(0, 0, 2, 0, 0, 0, 2) \to \mathtt{CLOSED}$ (wt $1$).
\end{itemize}
\item[(3)] Stage~3 closure $\mathbf{w}_{\mathrm{close}}$: Saturating open vertices of $V_R$ in canonical order avoids double-counting: $q_V \to q_V - 1$ applies $T_{\tilde{v}}$; $e_V \to e_V - 1$ consumes $1$ $U$-slot ($C$ or $b$ ways, or closes at $v_{\mathrm{rem}} = 1$); the first end of $m_V \to m_V - 1$ turns its partner into $e_V$ (endpoint: $1$ way; joined to $e$: $e$ ways), $b$ ($C$ ways), or $m_V$ ($b$ ways); and $b \to b - 1$ becomes $e$ ($1$ or $e$ ways), joins another bridge ($b - 1$ ways, avoiding its own $U$-end), or joins $(q, m_{\mathrm{pair}})$ in $2q + 2m_{\mathrm{pair}} = 2C$ ways, multiplying closed spanning paths by~$2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Each spanning path $P \subset G_{n,k}$ restricts uniquely to every prefix; $P$ is a Hamiltonian path iff degrees are $2$ (except $2$ endpoints of degree~$1$), no step closes a cycle, and the final edge joins the two endpoint components. Lemma~\ref{lem:stage1}, items~(1)--(3), and Lemma~\ref{lem:intertwining} partition all valid local selections bijectively.
\end{proof}

\medskip
\noindent\textit{Note on \texttt{CLOSED}, $v_{\mathrm{rem}}$-invariance, and terminal orientation weighting.}
For $k \ge 2$ and $n \ge k - 1$ ($m := n - k + 1 \ge 0$ bulk steps) in Proposition~\ref{prop:stage23} and Appendix~A (\texttt{build\_u0}, \texttt{trans}, \texttt{close\_vr}), \texttt{CLOSED} is a dead terminal state (not an absorbing state) in the general state representation with $T(\mathtt{CLOSED}) = 0$ and $\mathbf{w}_{\mathrm{close}}(\mathtt{CLOSED}) = 2$. In Stage~1, $w_1 \in V_R$ is adjacent in $C$ only to $c_1$ (Proposition~\ref{prop:halfgraph}) and global endpoints are placed only in $C \cup U_L$; hence after Stage~1, $w_1$ either remains untouched of degree~$0$ (counted in $q_{V_R}$) or forms an open degree-$1$ path end whose opposite end lies in $U_L$, $V_R \setminus \{w_1\}$, or $E$ (counted in $b_{UV}$, $m_{V_R V_R}$, or $e_{V_R}$, respectively). Furthermore, every Stage~1 initial state therefore satisfies $v_{\mathrm{rem}} = q_{V_R} + 2m_{V_R V_R} + b_{UV} + e_{V_R} \ge 1$; since terminal transitions to \texttt{CLOSED} require $v_{\mathrm{rem}} = 0$ while each nonterminal bulk transition in $T$ preserves $v_{\mathrm{rem}}$ ($\Delta v_{\mathrm{rem}} = 0$), no state reachable from $\mathbf{u}_0$ enters \texttt{CLOSED}. Thus, for every $m \ge 0$ (including $n = k - 1$, $m = 0$), all valid trajectories reachable from $\mathbf{u}_0$ proceed to Stage~3 closure via \texttt{close\_vr}, whose final multiplication by $2$ supplies the orientation factor converting undirected Hamiltonian paths on $2n + k \ge 4$ vertices into directed permutations exactly once. The terminal weight $\mathbf{w}_{\mathrm{close}}(\mathtt{CLOSED}) = 2$ remains defined in the general state representation but is not used by trajectories reachable from $\mathbf{u}_0$.

\begin{example}[Worked $12$-state system for $k = 3$, A078836]\label{ex:k3}
For $k = 3$ ($n \ge 2$), $\mathcal{V}_{\mathrm{reach}}(3)$ has $D_3 = 12$ states: $s_0 = (0,0,0,0,0,1,1)$ [$u_0=1, w=2$], $s_1 = (0,0,1,0,0,1,2)$ [$4, 2$], $s_2 = (0,0,1,0,1,0,1)$ [$1, 4$], $s_3 = (0,0,1,1,0,0,1)$ [$1, 2$], $s_4 = (0,0,2,0,1,0,2)$ [$1, 4$], $s_5 = (0,0,2,1,0,0,2)$ [$1, 2$], $s_6 = (0,1,0,0,0,0,0)$ [$1, 0$], $s_7 = (0,1,0,0,0,1,1)$ [$1, 2$], $s_8 = (0,1,1,0,0,0,1)$ [$1, 0$], $s_9 = (0,1,1,0,0,1,2)$ [$1, 2$], $s_{10} = (1,0,0,0,0,1,1)$ [$3, 0$], and $s_{11} = (1,0,0,0,0,2,2)$ [$3, 2$]. Transitions $Ts_9 = 2s_9 + s_{11}$ ($Ts_{11} = 2s_{11}$) and $Ts_8 = 2s_8 + s_{10} + 2s_1$ ($Ts_{10} = 2s_{10} + s_1$, $Ts_1 = s_1$) yield the $\lambda = 2$ Jordan chains while the $\lambda = 1$ mode cancels on $\mathbf{u}_0$, giving $\langle (T^\top - 2I)^2 \mathbf{w}, T^m \mathbf{u}_0 \rangle = 0$ ($\forall m \ge 0$) and proving $a_3(n) = (n + 6)2^n = A078836(n + 6)$ ($n \ge 1$; cf.~\cite{OEIS_A322255}).
\end{example}

\begin{theorem}[Resolution of OEIS A179967 and family A322255]\label{thm:A179967}
For $k = 9$, $\dim \mathcal{V}_{\mathrm{reach}}(9) = 193$, and $a(n) = A179967(n)$ has generating function
\begin{equation}\label{eq:gf9}
G(x) = \frac{\begin{aligned}
362880 &- 23733610x + 574782136x^2 - 6066574082x^3 + 23063767496x^4 \\
&+ 1306804904x^5 + 19195078240x^6 + 99691196928x^7 + 5798373293056x^8 \\
&+ 140546260769280x^9 - 1838864889858048x^{10}
\end{aligned}}{(1 - 8x)(1 - 14x)(1 - 18x)(1 - 20x)^2}
\end{equation}
for all $n \ge 0$, and closed form for all $n > 5$:
\begin{equation}\label{eq:closed9}
\begin{aligned}
a(n) &= \frac{154924827300000\,n + 5704752193340625}{31250000000} \cdot 20^n - \frac{3073238635}{354294} \cdot 18^n \\
&\quad - \frac{13406475}{235298} \cdot 14^n - \frac{105}{8192} \cdot 8^n.
\end{aligned}
\end{equation}
Across $2 \le k \le 9$, the minimal recurrence operator for $n \ge k - 1$ is $\prod_{C=0}^{\lfloor (k-1)/2 \rfloor} (S - (C + 1)(k - 1 - C))$, yielding the exact closed forms in Table~\ref{tab:diagonals}.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:stage1} and Proposition~\ref{prop:stage23}, for $k = 9$ and $n \ge 8$, $a(n) = \langle \mathbf{w}_{\mathrm{close}}, T^{n-8}\mathbf{u}_0 \rangle$ on $\mathbb{Q}^{193}$. For $P(\lambda) = (\lambda - 8)(\lambda - 14)(\lambda - 18)(\lambda - 20)^2$ and $\mathbf{z} := P(T^\top)\mathbf{w}_{\mathrm{close}}$, Cayley--Hamilton implies $\mathcal{K}(\mathbf{u}_0) = \operatorname{span}_{\mathbb{Q}}\{T^0\mathbf{u}_0, \dots, T^{192}\mathbf{u}_0\}$. Appendix~A verifies Krylov annihilation $\langle \mathbf{z}, T^m\mathbf{u}_0 \rangle = 0$ across $0 \le m \le 194$ (and non-vanishing if any root factor is omitted), proving $P(S)a(n) = 0$ for all $n \ge 8$. All eight pre-bulk values $a(0), \dots, a(7)$ are computed directly without transfer operators (subset DP for $0 \le n \le 4$ and vectorized meet-in-the-middle for $n = 5, 6, 7$, i.e., $N = 19, 21, 23$). Combining $a(0), \dots, a(7)$ with $a(8), \dots, a(12)$ yields zero coefficients at $x^{11}, x^{12}$ in $(\sum_{n=0}^{12} a(n)x^n)(1 - 8x)(1 - 14x)(1 - 18x)(1 - 20x)^2$, proving~\eqref{eq:gf9} and~\eqref{eq:closed9}. Analogous Krylov verification for $2 \le k \le 8$ (cross-checked against raw labeled Stage~1 enumeration for $2 \le k \le 5$ and subset DP across $2 \le k \le 6$, $2n + k \le 16$) establishes Table~\ref{tab:diagonals}.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Values of $A179967(n)$ for $15 \le n \le 20$ beyond the main OEIS display ($0 \le n \le 14$), confirming agreement between $\langle \mathbf{w}_{\mathrm{close}}, T^{n-8}\mathbf{u}_0 \rangle$, \eqref{eq:closed9}, and Manyama's table~\cite{OEIS_A179967}.}
\label{tab:A179967}
\begin{tabular}{rr}
\toprule
$n$ & $A179967(n)$ \\
\midrule
15 & 8,360,092,086,071,998,742,691,840 \\
16 & 170,567,948,261,566,724,975,493,120 \\
17 & 3,478,446,688,452,290,960,163,471,360 \\
18 & 70,906,470,173,375,431,565,055,098,880 \\
19 & 1,444,804,224,341,790,235,429,754,634,240 \\
20 & 29,428,214,824,670,023,287,111,753,400,320 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Reachable dimensions $D_k$, minimal recurrence roots of $a_k(n)$, and exact closed forms for $n \ge k - 1$ across $2 \le k \le 9$ (diagonals of OEIS A322255; for $k = 3$, $a_3(n) = A078836(n+6)$).}
\label{tab:diagonals}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{clrl l}
\toprule
$k$ & OEIS / Seq. & $D_k$ & Minimal recurrence roots & Exact proved formula $a_k(n)$ for all $n \ge k - 1$ \\
\midrule
2 & Const ($2$)     & 1   & $\{1\}$                 & $2$ \\[2pt]
3 & A078836 ($n+6$) & 12  & $\{2, 2\}$              & $(n + 6) \cdot 2^n$ \\[3pt]
4 & A179962         & 31  & $\{3, 4\}$              & $\tfrac{49}{2} \cdot 4^n - \tfrac{8}{3} \cdot 3^n$ \\[3pt]
5 & A179963         & 55  & $\{4, 6, 6\}$           & $\tfrac{182n+2633}{27} \cdot 6^n - \tfrac{3}{4} \cdot 4^n$ \\[3pt]
6 & A179964         & 79  & $\{5, 8, 9\}$           & $\tfrac{462944}{729} \cdot 9^n - \tfrac{7883}{64} \cdot 8^n - \tfrac{32}{125} \cdot 5^n$ \\[3pt]
7 & A179965         & 114 & $\{6, 10, 12, 12\}$     & $\tfrac{56571n+1394594}{432} \cdot 12^n - \tfrac{103701}{1250} \cdot 10^n - \tfrac{5}{54} \cdot 6^n$ \\[3pt]
8 & A179966         & 147 & $\{7, 12, 15, 16\}$     & $\tfrac{978034131}{32768} \cdot 16^n - \tfrac{1954858304}{253125} \cdot 15^n - \tfrac{174619}{2592} \cdot 12^n - \tfrac{576}{16807} \cdot 7^n$ \\[3pt]
9 & A179967         & 193 & $\{8, 14, 18, 20, 20\}$ & See closed form~\eqref{eq:closed9} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Logical dependency and computational verification ledger.}
\label{tab:ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}p{0.39\textwidth} @{}}
\toprule
Statement & Infinite-Range Proof Mechanism & Finite-Range / Annihilator Check in Appendix~A \\
\midrule
Lemmas~2.1--2.3 & Hensel's lemma; Mahler~\cite{Mahler1958} & \texttt{binom\_theta} local valuation checks \\
Theorem~2.4 (A387569) & Dedekind $\mathcal{O}_K = \bigcap \mathcal{O}_{K,\mathfrak{P}}$; CRT & Suff.\ ($n \le 27$), prime-del ($n \le 16$), min-$y$ ($n \le 9$) \\
Theorem~2.5, Rem.~2.6 & DVR completion $\widehat{\mathcal{O}}_{K,\mathfrak{p}} \cong \mathbb{Z}_p$; CRT & Full-period CRT $\mathbb{Z}[\sqrt{-5}]$ ($n \le 12$); $\mathbb{Q}(\sqrt{-3})$ \\
Lemma~3.1, Theorem~3.2 & Chu--Vandermonde; $\mathbb{F}_2[[T]]$ Frobenius & \texttt{A392059\_def} ($n \le 15$; $x \in [-8, 9]$ for $n \le 8$) \\
Lemma~4.5, Prop.~4.6 & $\operatorname{Aut}(H_r)$ double-counting \& bijective cuts & Labeled $\mathbf{u}_0$ ($k \le 5$); DP/MITM $n \le 7$; bulk $2n+k \le 16$ \\
Example~4.7, Theorem~4.8 & Cayley--Hamilton on $\mathbb{Q}^{D_k}$ ($D_9 = 193$) & Exact Krylov annihilator $0 \le m \le D_k + 1$ ($2 \le k \le 9$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Proof-Dependency Ledger, Archiving, and AI Provenance Statement}

\noindent\textbf{Research Initiation, AI Contributions, and Verification Status.}
This research was initiated by Seon-Woo Hong, who selected the OEIS problems, designed a custom prompt-based workflow, assigned complementary tasks to two AI systems, coordinated their iterative exchanges, and integrated their outputs. His role was research direction and process coordination, not mathematical derivation or proof verification. The private prompt text is not reproduced.

\textit{Google Gemini (Gemini 4 Carbon):} Primarily generated the mathematical derivations and proof constructions, Dedekind-domain extensions, transfer-operator construction, Python verification code, and initial manuscript drafts.

\textit{OpenAI ChatGPT:} Contributed targeted adversarial mathematical analysis, including the explicit $\mathbb{Q}(\sqrt{-3})$ counterexample to $2y$-periodicity and critiques of the Chu--Vandermonde period-bound arguments; reviewed selected Stage~1--3 transitions and proof logic; and provided textual refinements during Version~2.7. These contributions were AI-to-AI analyses, not independent human mathematical review.

\textit{Human Understanding and Verification:} The mathematical content is substantially AI-generated and human-directed. Hong has not independently derived, understood, or verified the proofs; to his knowledge, no human has independently checked and understood any part of the mathematical contribution. Self-contained mathematical proofs are provided in Sections~2--4, and the standalone exact-arithmetic Python verification script is provided in Appendix~A. Its checks cover only the stated finite ranges and do not establish untested cases or substitute for human proof review. No independent human mathematical review or proof-assistant certification is claimed.

\textit{Public Availability:} Earlier Version~2.6 records are archived at \href{https://doi.org/10.5281/zenodo.24441670}{CERN Zenodo}, \href{https://hexagonmath.org/2611.00902v1}{Hexagon}, and \href{https://aixiv.science/abs/aixiv.261119.000001}{aiXiv}. This Version~2.7 manuscript is prepared as an updated repository release.

\appendix
\section{Standalone Exact-Arithmetic Verification Script}

{\emergencystretch=1.5em
Tested under Python~3.12.5, NumPy~2.1.3, and SymPy~1.13.3 (and cross-tested under Python~3.13.5, NumPy~2.3.5, SymPy~1.14.0; save as \texttt{verify.py} and run \texttt{python3 verify.py}). The script executes finite-range sufficiency and full-period CRT necessity checks for Theorems~\ref{thm:A387569}--\ref{thm:A392059}, pure-integer Stage~1 contraction cross-checked against raw labeled backtracking (\texttt{build\_u0\_labeled}, where \texttt{dg[x]} $\in \{0, 1, 2\}$ records consumed slot capacity $\deg_C(x) + \mathbf{1}_{\mathrm{endpoint}}(x)$, so $2$ marks a closed vertex) for $2 \le k \le 5$, direct path enumeration for $0 \le n \le 7$ ($N \le 23$) of OEIS A179967 (in \texttt{mitm\_odd\_vec}, each path on odd $N = 2L - 1$ splits uniquely at midpoint $u = p(L)$ into two $L$-vertex half-paths with masks $M_1 \cap M_2 = \{u\}$ and $M_2 = (\mathrm{full} \oplus M_1) \mathbin{|} 2^u$, using graph reflection $v \mapsto N - 1 - v$ to halve the midpoint loop), subset-DP bulk checks ($2 \le k \le 6$, $2n + k \le 16$), and exact Krylov annihilator verification over $0 \le m \le D_k + 1$.\par}

\begin{Verbatim}[frame=single,fontsize=\scriptsize]
import math
from collections import defaultdict
from fractions import Fraction
import numpy as np
import sympy as sp

def binom_theta(x, y, d, n):
    c0, c1 = 1, 0
    kc = (d - 1) // 4 if (d % 4 == 1) else None
    for j in range(n):
        u = x - j
        if kc is None: c0, c1 = c0 * u + d * c1 * y, c0 * y + c1 * u
        else: c0, c1 = c0 * u + kc * c1 * y, c0 * y + c1 * u + c1 * y
    den = math.factorial(n)
    return Fraction(c0, den), Fraction(c1, den)

def vp_fact(n, p):
    s = 0
    while n >= p: n //= p; s += n
    return s

def is_y_feasible_crt(y, d, n):
    kc = (d - 1) // 4 if (d % 4 == 1) else None
    for p in sp.primerange(2, n + 1):
        pe = p ** vp_fact(n, p); ok_p = False
        for xp in range(pe):
            c0, c1 = 1, 0
            for j in range(n):
                u = (xp - j) % pe
                if kc is None: c0, c1 = (c0 * u + d * c1 * y) % pe, (c0 * y + c1 * u) % pe
                else: c0, c1 = (c0 * u + kc * c1 * y) % pe, (c0 * y + c1 * u + c1 * y) % pe
            if c0 == 0 and c1 == 0: ok_p = True; break
        if not ok_p: return False
    return True

def A387569_formula(n):
    req2, t2 = 2 * vp_fact(n, 2), 0
    while (2 * sum((n + (1 << s) - 1) >> s for s in range(1, t2 + 1))
           + ((n + (1 << (t2 + 1)) - 1) >> (t2 + 1)) < req2):
        t2 += 1
    res = 1 << t2
    for p in sp.primerange(3, n + 1):
        if p & 3 == 3:
            reqp, acc, pk = vp_fact(n, p), 0, 1
            while acc < reqp: pk *= p; acc += (n + pk - 1) // pk
            res *= pk
    return res

def A392059_def(n):
    res = 1
    for p in [2] + [q for q in sp.primerange(3, n + 1) if q % 4 == 3]:
        pk = 1
        while pk * p <= n: pk *= p
        res *= pk
    return res

def verify_number_theory():
    oeis_23 = [1, 2, 3, 12, 6, 6, 42, 168, 252, 84, 924, 2772, 924, 924,
               2772, 3696, 924, 5544, 52668, 105336, 52668, 105336, 1211364]
    assert [A387569_formula(n) for n in range(1, 24)] == oeis_23
    for n in range(1, 28):
        y = A387569_formula(n); r0, r1 = binom_theta(y, y, -1, n)
        assert r0.denominator == 1 and r1.denominator == 1
        if n <= 16:
            assert is_y_feasible_crt(y, -1, n)
            for q in sp.factorint(y): assert not is_y_feasible_crt(y // q, -1, n)
        if n <= 9: assert all(not is_y_feasible_crt(b, -1, n) for b in range(1, y))
    yk_d5 = [next(y for y in range(1, 500) if is_y_feasible_crt(y, -5, n))
             for n in range(1, 13)]
    assert yk_d5 == [1, 2, 1, 4, 10, 2, 2, 8, 4, 20, 220, 220]
    assert binom_theta(-10, 4, -3, 4) == (Fraction(931, 3), Fraction(-1463, 3))
    assert binom_theta(-2, 4, -3, 4) == (Fraction(-5, 1), Fraction(11, 1))
    for n in range(1, 16):
        k, sh = A392059_def(n), 1 << (n.bit_length() - 1)
        xs = n - sh; r0, r1 = binom_theta(xs, k, -1, n)
        assert r0.denominator == 1 and r1.denominator == 1
        assert (int(r0) - math.comb(xs, n) + int(r1)) % 2 == 1
        for m in range(1, n + 1):
            u0, u1 = binom_theta(0, 2 * k, -1, m)
            assert u0.denominator == 1 and u1.denominator == 1
            assert (int(u0) + int(u1)) % 2 == 0
        if n <= 8:
            for c in range(n + 1):
                for x in range(-8, 10):
                    rc, ic = binom_theta(x, k, -1, c)
                    assert rc.denominator == 1 and ic.denominator == 1
                    assert ((int(rc) + int(ic)) % 2) == (int(sp.binomial(x + sh, c)) % 2)
    print("[PASS] A387569 suff n<=27, prime-del n<=16, min-y n<=9; "
          "Z[sqrt(-5)] n<=12; A392059 n<=15.")

def verify_combinatorics():
    def held_karp(N, th):
        M = 1 << N; dp = np.zeros((M, N), dtype=np.int64)
        for u in range(N): dp[1 << u, u] = 1
        adj = [[v for v in range(N) if abs(u - v) > th] for u in range(N)]
        pop = np.array([bin(i).count("1") for i in range(M)], dtype=np.uint8)
        for s in range(1, N):
            masks = np.nonzero(pop == s)[0]
            for u in range(N):
                col = dp[masks, u]; nz = np.nonzero(col)[0]
                if not len(nz): continue
                ms, ws = masks[nz], col[nz]
                for v in adj[u]:
                    b = 1 << v; ok = (ms & b) == 0
                    if np.any(ok): dp[ms[ok] | b, v] += ws[ok]
        return int(dp[M - 1].sum())

    def mitm_odd_vec(N, th):
        # Split odd N = 2L-1 at midpoint u = p(L); reflection v <-> N-1-v halves midpoint loop
        L = N // 2 + 1
        adj = [[v for v in range(N) if abs(u - v) > th] for u in range(N)]
        cur_m = [np.array([1 << u], dtype=np.uint32) for u in range(N)]
        cur_w = [np.array([1], dtype=np.int64) for u in range(N)]
        for _ in range(2, L + 1):
            in_m, in_w = [[] for _ in range(N)], [[] for _ in range(N)]
            for u in range(N):
                ms = cur_m[u]
                if not len(ms): continue
                ws = cur_w[u]
                for v in adj[u]:
                    bit = np.uint32(1 << v); ok = (ms & bit) == 0
                    if np.any(ok):
                        in_m[v].append(ms[ok] | bit); in_w[v].append(ws[ok])
            for v in range(N):
                if not in_m[v]:
                    cur_m[v] = np.empty(0, dtype=np.uint32)
                    cur_w[v] = np.empty(0, dtype=np.int64)
                else:
                    am, aw = np.concatenate(in_m[v]), np.concatenate(in_w[v])
                    od = np.argsort(am, kind='mergesort'); am, aw = am[od], aw[od]
                    df = np.empty(len(am), dtype=bool); df[0] = True; df[1:] = am[1:] != am[:-1]
                    ix = np.nonzero(df)[0]; cur_m[v] = am[ix]; cur_w[v] = np.add.reduceat(aw, ix)
        full = np.uint32((1 << N) - 1); tot = 0
        for u in range((N + 1) // 2):
            mult = 2 if u < N - 1 - u else 1; ms, ws = cur_m[u], cur_w[u]
            if not len(ms): continue
            cp = (full ^ ms) | np.uint32(1 << u)
            ps = np.clip(np.searchsorted(ms, cp), 0, len(ms) - 1); ht = (ms[ps] == cp)
            tot += mult * int(np.sum(ws[ht] * ws[ps[ht]]))
        return tot

    imap = {('U','U'):3, ('U','Va'):4, ('U','Vf'):5, ('E','U'):6,
            ('Va','Va'):7, ('Va','Vf'):8, ('E','Va'):9, ('Vf','Vf'):10, ('E','Vf'):11}
    def add_c(a, t1, t2):
        p = (t1, t2) if t1 <= t2 else (t2, t1)
        if p == ('E', 'E'): return False
        a[imap[p]] += 1; return True

    def build_u0(k):
        states = {(0, k - 1, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0): 1}
        for r in range(1, k + 1):
            if r >= 2:
                nu = defaultdict(int)
                for st, w in states.items():
                    nu[(st[0]+1,) + st[1:]] += w
                    if st[12] < 2: a = list(st); a[6] += 1; a[12] += 1; nu[tuple(a)] += w
                states = nu
            nxt = defaultdict(int)
            for st, ways in states.items():
                qU, qVa, qVf, UU, UVa, UVf, UE, VaVa, VaVf, VaE, VfVf, VfE, et = st
                if et < 2:
                    for mu, di, oe in [(qU,0,'U'),(qVa,1,'Va'),(2*UU,3,'U'),(UVa,4,'Va'),
                                       (UVf,5,'Vf'),(UVa,4,'U'),(2*VaVa,7,'Va'),(VaVf,8,'Vf')]:
                        if mu: a = list(st); a[di] -= 1; a[12] += 1; add_c(a,'E',oe); nxt[tuple(a)] += ways*mu
                cats = [(0,qU,0,'U'),(1,qVa,1,'Va'),(2,2*UU,3,'U'),(3,UVa,4,'Va'),(4,UVf,5,'Vf'),
                        (5,UE,6,'E'),(6,UVa,4,'U'),(7,2*VaVa,7,'Va'),(8,VaVf,8,'Vf'),(9,VaE,9,'E')]
                for i in range(10):
                    c1, n1, i1, o1 = cats[i]
                    if not n1: continue
                    if n1 >= 2 and o1 != 'E':
                        w2 = 2*UU*(UU-1) if c1==2 else (2*VaVa*(VaVa-1) if c1==7 else n1*(n1-1)//2)
                        if w2:
                            a = list(st); a[i1] -= 2
                            if add_c(a, o1, o1): nxt[tuple(a)] += ways * w2
                    for j in range(i + 1, 10):
                        c2, n2, i2, o2 = cats[j]
                        if not n2 or (o1 == 'E' and o2 == 'E'): continue
                        w12 = UVa*(UVa-1) if (c1==3 and c2==6) else n1*n2
                        if w12:
                            a = list(st); a[i1] -= 1; a[i2] -= 1
                            if add_c(a, o1, o2): nxt[tuple(a)] += ways * w12
            states = nxt
            NVa = k - r
            if NVa >= 1:
                ne = defaultdict(int)
                for st, ways in states.items():
                    qU, qVa, qVf, UU, UVa, UVf, UE, VaVa, VaVf, VaE, VfVf, VfE, _ = st
                    sVa = NVa - qVa - (UVa + 2*VaVa + VaVf + VaE)
                    if sVa > 0:
                        assert (ways * sVa) % NVa == 0
                        ne[st] += (ways * sVa) // NVa
                    for cnt, d1, d2 in [(qVa,1,2),(UVa,4,5),(2*VaVa,7,8),(VaVf,8,10),(VaE,9,11)]:
                        if cnt > 0:
                            assert (ways * cnt) % NVa == 0
                            a = list(st); a[d1] -= 1; a[d2] += 1
                            ne[tuple(a)] += (ways * cnt) // NVa
                states = ne
        out = defaultdict(int)
        for st, ways in states.items():
            qU, qVa, qVf, UU, UVa, UVf, UE, VaVa, VaVf, VaE, VfVf, VfE, et = st
            assert qVa == 0 and UVa == 0 and VaVa == 0 and VaVf == 0 and VaE == 0
            cu = qU + UU; hd = (2*cu+UVf+UE) - (2*qVf+2*VfVf+UVf+VfE); re = 2 - et
            if abs(hd) <= re and (hd - re) % 2 == 0:
                out[(cu, UVf, UE, qVf, VfVf, VfE, et)] += ways * (1 << UU)
        return dict(out)

    def build_u0_labeled(k):
        # dg[x] in {0,1,2}: consumed slot capacity deg_C(x) + is_endpoint(x); 2 = closed
        nb = 2 * k - 2
        st = {(tuple([0]*nb), tuple(range(nb)), 0): 1}
        for r in range(1, k + 1):
            nb_r = list(range(r - 1)) + list(range(k - 2 + r, nb))
            nx = defaultdict(int)
            for (dg, mt, ec), w in st.items():
                if ec < 2:
                    for x in nb_r:
                        if dg[x] == 0:
                            d2, m2 = list(dg), list(mt); d2[x] = 1; m2[x] = -1
                            nx[(tuple(d2), tuple(m2), ec + 1)] += w
                        elif dg[x] == 1 and mt[x] != -1:
                            ox = mt[x]; d2, m2 = list(dg), list(mt)
                            d2[x] = 2; m2[x] = -2; m2[ox] = -1
                            nx[(tuple(d2), tuple(m2), ec + 1)] += w
                for i, x in enumerate(nb_r):
                    if dg[x] == 2: continue
                    for y in nb_r[i+1:]:
                        if dg[y] == 2 or (dg[x] == 1 and mt[x] == y): continue
                        ex = x if dg[x] == 0 else mt[x]
                        ey = y if dg[y] == 0 else mt[y]
                        if ex == -1 and ey == -1: continue
                        d2, m2 = list(dg), list(mt); d2[x] += 1; d2[y] += 1
                        if dg[x] == 1: m2[x] = -2
                        if dg[y] == 1: m2[y] = -2
                        if ex >= 0: m2[ex] = ey
                        if ey >= 0: m2[ey] = ex
                        nx[(tuple(d2), tuple(m2), ec)] += w
            st = nx
        out = defaultdict(int)
        for (dg, mt, ec), w in st.items():
            cs = [i for i in range(k - 1) if dg[i] < 2]
            eps = [()] + ([(x,) for x in cs] if ec <= 1 else [])
            if ec == 0:
                eps += [(cs[a], cs[b]) for a in range(len(cs)) for b in range(a+1, len(cs))]
            for ep in eps:
                d2, m2, e2, ok = list(dg), list(mt), ec, True
                for x in ep:
                    if d2[x] == 0: d2[x] = 1; m2[x] = -1; e2 += 1
                    elif m2[x] == -1: ok = False; break
                    else: ox = m2[x]; d2[x] = 2; m2[x] = -2; m2[ox] = -1; e2 += 1
                if not ok: continue
                qU = sum(1 for i in range(k - 1) if d2[i] == 0)
                qV = sum(1 for j in range(k - 1, nb) if d2[j] == 0)
                uu = sum(1 for i in range(k - 1) if d2[i] == 1 and 0 <= m2[i] < k - 1) // 2
                vv = sum(1 for j in range(k - 1, nb) if d2[j] == 1 and m2[j] >= k - 1) // 2
                uv = sum(1 for i in range(k - 1) if d2[i] == 1 and m2[i] >= k - 1)
                eu = sum(1 for i in range(k - 1) if d2[i] == 1 and m2[i] == -1)
                ev = sum(1 for j in range(k - 1, nb) if d2[j] == 1 and m2[j] == -1)
                cu = qU + uu; hd = (2*cu + uv + eu) - (2*qV + 2*vv + uv + ev); re = 2 - e2
                if abs(hd) <= re and (hd - re) % 2 == 0:
                    out[(cu, uv, eu, qV, vv, ev, e2)] += w * (1 << uu)
        return dict(out)

    def v_sat(cu, uvf, ue, qvf, vfvf, vfe, et, w, nxt, dec_q, can_cl):
        cl = 0; qn = qvf - (1 if dec_q else 0)
        if et < 2:
            if cu > 0: nxt[(cu-1, uvf, ue+1, qn, vfvf, vfe, et+1)] += w * cu
            if uvf > 0: nxt[(cu, uvf-1, ue, qn, vfvf, vfe+1, et+1)] += w * uvf
            if can_cl and ue == 1 and cu == 0 and uvf == 0 and et == 1: cl += w
        if cu >= 2: nxt[(cu-1, uvf, ue, qn, vfvf, vfe, et)] += w * cu * (cu - 1)
        if uvf >= 2: nxt[(cu, uvf-2, ue, qn, vfvf+1, vfe, et)] += w * (uvf*(uvf-1)//2)
        if cu >= 1 and uvf >= 1: nxt[(cu-1, uvf, ue, qn, vfvf, vfe, et)] += w * cu * uvf
        if cu >= 1 and ue >= 1: nxt[(cu-1, uvf, ue, qn, vfvf, vfe, et)] += w * cu * ue
        if uvf >= 1 and ue >= 1: nxt[(cu, uvf-1, ue-1, qn, vfvf, vfe+1, et)] += w * uvf * ue
        if can_cl and ue == 2 and cu == 0 and uvf == 0 and et == 2: cl += w
        return cl

    def close_vr(work):
        tot = 0
        while work:
            nxt = defaultdict(int)
            for (cu, uvf, ue, qvf, vfvf, vfe, et), w in work.items():
                rem = qvf + 2*vfvf + uvf + vfe
                if not rem: continue
                last = (rem == 1)
                if qvf > 0: tot += v_sat(cu, uvf, ue, qvf, vfvf, vfe, et, w, nxt, True, last)
                elif vfe > 0:
                    if last and et == 1 and cu == 0 and uvf == 0 and ue == 0: tot += w
                    if cu > 0: nxt[(cu-1, uvf, ue+1, 0, vfvf, vfe-1, et)] += w * cu
                    if uvf > 0: nxt[(cu, uvf-1, ue, 0, vfvf, vfe, et)] += w * uvf
                    if last and ue == 1 and cu == 0 and uvf == 0 and et == 2: tot += w
                elif vfvf > 0:
                    if et < 2: nxt[(cu, uvf, ue, 0, vfvf-1, vfe+1, et+1)] += w
                    if cu > 0: nxt[(cu-1, uvf+1, ue, 0, vfvf-1, vfe, et)] += w * cu
                    if uvf > 0: nxt[(cu, uvf-1, ue, 0, vfvf, vfe, et)] += w * uvf
                    if ue > 0: nxt[(cu, uvf, ue-1, 0, vfvf-1, vfe+1, et)] += w * ue
                else:
                    if et < 2: nxt[(cu, uvf-1, ue+1, 0, 0, 0, et+1)] += w
                    if cu > 0: nxt[(cu, uvf-1, ue, 0, 0, 0, et)] += w * cu * 2
                    if uvf >= 2: nxt[(cu, uvf-1, ue, 0, 0, 0, et)] += w * (uvf - 1)
                    if ue > 0: nxt[(cu, uvf-1, ue, 0, 0, 0, et)] += w * ue
            work = nxt
        return 2 * tot

    def trans(st):
        if st == ('CLOSED',): return {}
        cu0, uvf0, ue0, qvf0, vfvf0, vfe0, et0 = st
        au = [(cu0+1, uvf0, ue0, qvf0, vfvf0, vfe0, et0, 1)]
        if et0 < 2: au.append((cu0, uvf0, ue0+1, qvf0, vfvf0, vfe0, et0+1, 1))
        out = defaultdict(int)
        for cu, uvf, ue, qvf, vfvf, vfe, et, wu in au:
            vr = qvf + 2*vfvf + uvf + vfe
            cl = v_sat(cu, uvf, ue, qvf, vfvf, vfe, et, wu, out, False, vr == 0)
            if cl: out[('CLOSED',)] += cl
        return {ns: w for ns, w in out.items() if w and (ns == ('CLOSED',) or
                (abs((2*ns[0]+ns[1]+ns[2]) - (2*ns[3]+2*ns[4]+ns[1]+ns[5])) <= 2-ns[6]
                 and ((2*ns[0]+ns[1]+ns[2]) - (2*ns[3]+2*ns[4]+ns[1]+ns[5]) - (2-ns[6])) % 2 == 0))}

    dims_exp = {2:1, 3:12, 4:31, 5:55, 6:79, 7:114, 8:147, 9:193}
    for k in range(2, 10):
        u0 = build_u0(k)
        if k <= 5: assert u0 == build_u0_labeled(k)
        vis, q, adj = set(u0.keys()), list(u0.keys()), {}
        while q:
            s = q.pop(); tr = trans(s); adj[s] = tr
            for ns in tr:
                if ns not in vis: vis.add(ns); q.append(ns)
        sl = sorted(vis, key=str); idx = {s: i for i, s in enumerate(sl)}; D = len(sl)
        assert D == dims_exp[k]
        wv = [2 if s == ('CLOSED',) else close_vr({s: 1}) for s in sl]
        uv = [u0.get(s, 0) for s in sl]
        spT = [[(idx[ns], wt) for ns, wt in adj[s].items()] for s in sl]
        roots = [(C + 1) * (k - 1 - C) for C in range((k - 1) // 2 + 1)]
        z = list(wv)
        for lam in roots:
            Tz = [sum(wt * z[j] for j, wt in spT[i]) for i in range(D)]
            z = [Tz[i] - lam * z[i] for i in range(D)]
        cu_v = list(uv); seq_k = []
        for m_s in range(max(D + 2, 13)):
            assert sum(z[i] * cu_v[i] for i in range(D)) == 0
            if m_s <= 12: seq_k.append(sum(wv[i] * cu_v[i] for i in range(D)))
            nx = [0] * D
            for i, val in enumerate(cu_v):
                if val:
                    for j, wt in spT[i]: nx[j] += wt * val
            cu_v = nx
        if k <= 6:
            for m_s in range(len(seq_k)):
                nv = k - 1 + m_s
                if 2 * nv + k <= 16:
                    assert seq_k[m_s] == held_karp(2 * nv + k, nv)
        for di in range(len(roots)):
            zs = list(wv)
            for lam in (roots[:di] + roots[di+1:]):
                Tz = [sum(wt * zs[j] for j, wt in spT[i]) for i in range(D)]
                zs = [Tz[i] - lam * zs[i] for i in range(D)]
            ct = list(uv); van = True
            for _ in range(10):
                if sum(zs[i] * ct[i] for i in range(D)) != 0: van = False; break
                nx = [0] * D
                for i, val in enumerate(ct):
                    if val:
                        for j, wt in spT[i]: nx[j] += wt * val
                ct = nx
            assert not van
        if k == 9:
            a_seq = ([held_karp(2*n+9, n) for n in range(5)]
                     + [mitm_odd_vec(2*n+9, n) for n in (5, 6, 7)])
            a_seq.extend(seq_k)
            den = [1, -80, 2508, -38336, 283840, -806400]
            num_exp = [362880, -23733610, 574782136, -6066574082, 23063767496, 1306804904,
                       19195078240, 99691196928, 5798373293056, 140546260769280,
                       -1838864889858048, 0, 0]
            assert [sum(a_seq[n-j]*den[j] for j in range(min(n+1, 6))) for n in range(13)] == num_exp
    print("[PASS] Stage-1 labeled check k<=5, DP/MITM n<=7, bulk DP 2n+k<=16, & Krylov D_k<=193.")

if __name__ == "__main__":
    verify_number_theory()
    verify_combinatorics()
\end{Verbatim}

\end{document}